\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{amsmath,amssymb,booktabs}
\newcommand{\Needspace}[1]{\par\begingroup
  \dimen0=#1\relax
  \vskip0pt plus\dimen0\penalty-100\vskip0pt plus-\dimen0
  \vskip\dimen0\penalty9999\vskip-\dimen0\vskip0pt\endgroup}
\usepackage[unicode,bookmarksnumbered=true,hidelinks,pdfborder={0 0 0}]{hyperref}
\hypersetup{pdfauthor={Sławomir Dubiel},pdftitle={The cost of covering binary patterns under channel failures},pdfsubject={Preprint, version 0.5}}
\newcommand{\sect}[1]{\Needspace{8\baselineskip}\section{#1}}
\newcommand{\subsect}[1]{\Needspace{6\baselineskip}\subsection{#1}}
\newcommand{\claim}[1]{\par\addvspace{4pt}\Needspace{4\baselineskip}\noindent\textbf{#1.}\enspace}
\newcommand{\proof}{\par\noindent\textit{Proof.}\enspace}
\newcommand{\qed}{\unskip\nobreak\hspace{0.9em plus 1fill}\(\square\)}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\calV}{\mathcal V}
\newcommand{\ind}{\mathbf{1}}
\title{The cost of covering binary patterns\\under channel failures}
\author{\href{https://orcid.org/0009-0008-7628-398X}{Sławomir Dubiel}\\Independent researcher\\\href{mailto:slawomir.dubiel@gmail.com}{\mdseries\upshape slawomir.dubiel@gmail.com}}
\date{29 December 2026\quad{\small Preprint v0.5\quad\href{https://doi.org/10.5281/zenodo.25764330}{doi:10.5281/zenodo.25764330}}}
\begin{document}
\maketitle\thispagestyle{plain}
\setlength{\abovedisplayskip}{5pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{5pt plus 1pt minus 2pt}
\setlength{\abovedisplayshortskip}{2pt}
\setlength{\belowdisplayshortskip}{4pt}
\begin{abstract}
How many pulses can be saved by allowing a reading to activate fewer outputs? We study binary tests in which a failure removes every reading from one channel. For pair coverage on $2f+2$ channels with any $f\ge2$ failures and a prescribed round count, we determine the cost on one designated channel. For sufficiently large activation limit $L$ and sufficiently many outputs satisfying divisibility conditions, the exact saving over full and empty readings is $(R-\dist(R,2f\Z))/2$, where $R=L-1$. For every $L\ge3$ we characterize attainment of the half-mask bound. For fixed strength $2\le t<L$ under the positive profile, uniqueness and dual price assumptions of Section 7, we also determine the order of the excess cost and prove eventual periodicity on the classes where it is bounded.
In the three-channel model on $d\equiv1\pmod4$ the excess has least eventual period 40. For thirteen outputs a separate analytic argument gives the exact cost 491.
\end{abstract}
\sect{Model and results for pairs}
A reading is a binary mask on $[d]=\{1,\ldots,d\}$, identified with its set of active outputs. In each round every one of $b$ channels supplies one reading. Masks within a round are pairwise disjoint and have size at most $L$. The empty mask is allowed. Each channel starts and ends its reading at zero. One pulse activates one output and subsequently switches it off. The cost of a channel is the sum of its mask sizes. Masks may recur in different rounds.

Fix $f\ge2$, $L\ge3$ and $d\ge L$. Take $b=2f+2$. After deleting any $f$ channels, each of the four patterns on every pair of outputs must occur at least $f(f+2)$ times among the surviving readings. In particular, one hit per pattern survives the loss of any further $f(f+2)-1$ readings. Write
\[
 R=L-1,\quad C=\binom L2,\quad M=\binom d2/C,\quad g=2f+1,
 \qquad \eta=\dist(R,2f\Z).
\]
Assume
\begin{equation}
 fM\in\Z,\qquad R\mid f(d-1),\qquad N=fM+2,\qquad Q=fM-g. \label{eq:params}
\end{equation}
With exactly $N$ rounds we minimize the cost $K$ of a designated channel 0. The remaining channels are numbered 1 to $g$. Let $K_*$ denote the minimum and $K_F$ the minimum when every reading has size 0 or $L$. The minimum over an empty family is $+\infty$.

\claim{Theorem 1} Under \eqref{eq:params} every plan satisfies
\begin{align}
 K &\ge LQ+\lceil L/2\rceil+\ind_{\{2f\nmid R\}}, \label{eq:half}\\
 K &\ge LQ+1+(R+\eta)/2 \qquad (\eta\le2\ \text{or}\ R\ge4 f^2). \label{eq:dist}
\end{align}
For $\eta\le2$ both right hand sides coincide. Indeed $\eta$ and $R$ have the same parity, and $\eta=0$ precisely when $2f\mid R$. For $f=2$ the bound \eqref{eq:dist} thus holds for every $L\ge3$. Both bounds hold even if only pattern 11 is required and masks may overlap arbitrarily.

\claim{Theorem 2} For fixed $f,L$ and all sufficiently large $d$ satisfying \eqref{eq:params},
\begin{equation}
 K_F=L(Q+1),\qquad \bigl(K_*=LQ+\lceil L/2\rceil\enspace\Longleftrightarrow\enspace 2f\mid R\bigr), \label{eq:iff}
\end{equation}
where the first equality holds throughout this range. Let $2fa$ be the multiple of $2f$ nearest to $R$, choosing the smaller in a tie. If $a\ge g(2f+4)$, then
\begin{equation}
 K_*=LQ+1+(R+\eta)/2,\qquad K_F-K_*=(R-\eta)/2 . \label{eq:price}
\end{equation}
In both attainment statements for $K_*$ a single nonempty reading of size below $L$ suffices.

\subsect{Interpretation and scope}
For $f=2$ and $R=4u+j$, with $j=0,1,2,3$, the savings in the range of \eqref{eq:price} are $2u,2u,2u,2u+1$, respectively. The lower bound also applies to small devices. For instance, $d=81,L=9,f=2$ give $M=90$, $N=182$, $Q=175$ and $K\ge1\,580$ by \eqref{eq:half}. A verified plan with full and empty readings costs $1\,584$. Its restricted cost must be divisible by nine, so
\[
 K_F=1\,584,\qquad 1\,580\le K_*\le1\,584.
\]
The exact value of $K_*$ at 81 outputs remains open. The condition on $a$ restricts the mask size and gives no threshold in $d$.

Multiple coverage of patterns is studied through higher-index covering arrays \cite{calbert}. Here a failure deletes a whole group of rows of the array. Outputs are the factors. Pair counts and degree congruences are classical tools in covering design theory \cite{chee}. The sum of block sizes has also been studied for pairwise balanced designs \cite{davoodi}. Our question concerns that sum on one channel subject to simultaneous requirements on all groups of surviving channels. The hypergraph decompositions use a theorem of Keevash \cite{keevash}. For the classical problem of covering the edges of a complete graph by copies of one fixed graph, Caro and Yuster \cite{caro} determine the exact number of copies for large orders. Their objective does not incorporate pulse costs on channels.

\sect{From coverage to local constraints}
To prove Theorem 1 we retain only hits of pairs of ones. On the positive channels we enlarge all masks to size $L$, which can only add hits. For a pair $e$ let $v_i(e)$ count its hits on channel $i$. Suppressing $e$, write
\[
 \delta=f-v_0,\quad z_i=v_i-f\ (1\le i\le g),\quad W=\sum_{i=1}^g z_i,
 \quad \sigma=W-2\delta,\quad \mu=W/(2f),\quad q_i=\mu-z_i.
\]
For a function on pairs put $u(x)=\sum_{e\ni x}u(e)$ at a point $x$. Temporarily sorting the $z_i$ in increasing order, the conditions for groups with and without channel 0 give, respectively,
\[
                 \sum_{i=1}^{f+1}z_i\ge\delta,\qquad
                 \sum_{i=1}^{f+2}z_i\ge0 .
\]
The second inequality gives $W\ge0$. If $\delta>0$, then $z_{f+1}\ge1$, so $W\ge\delta+f\ge2\delta$. Thus $\sigma\ge0$. If $\sigma=0$, either $\delta=0$ and all $z_i=0$ by equality of averages, or $\delta=f$ and the $z_i$ consist of one zero and $2f$ ones. Indeed, in the latter case the last $f$ entries are ones and the first $f+1$ sum to $f$, none exceeding one. Colour such a pair by the position $i$ of its zero. Then $q_i=1$ and all other $q_j=0$. If $\delta=\sigma=0$, all $q_i$ vanish.

\claim{Lemma 1} On each pair,
\begin{equation}
 \dist(W,2f\Z)\le\sigma,\qquad \sum_i(-q_i)_+\le\sigma ,
 \qquad x_+=\max(x,0). \label{eq:local}
\end{equation}
\proof For $\delta\le0$ we have $0\le W\le\sigma$. Otherwise $\delta+f\le W$ and $\delta\le f$ give $2f-\sigma\le W\le2f+\sigma$.

Let $k$ count the $z_i>\mu$. Then $k\le2f$ since $\mu$ is at least the mean. If $k\ge f$, the sum of the largest $f$ values of $z_i-\mu$ is at most $W-\delta-f\mu=\sigma/2$. The largest $k$ have no greater average. If $k<f$ and $\delta\le0$, the remaining $g-k\ge f+2$ values of $z_i$ have nonnegative sum, so the negative parts cost at most $W\le\sigma$. If $k<f$ and $\delta>0$, the remaining sum is at least $\delta+f-k$. Now $W-\delta-f+k-k\mu\le W-2\delta$ since $\mu\ge\delta/f$ and $\delta\le f$.\qed

A full mask contributes $C$ pairs and degree $R$ at every point it contains. Hence for $i>0$, by \eqref{eq:params} and the definitions, with $\rho=1/f$,
\begin{equation}
\begin{aligned}
 R\mid z_i(x),\qquad \sum_e z_i(e)&=LR,\qquad
 \sum_iq_i=\mu,\quad \sum_x q_i(x)=LR/f,\\
 \sum_x\mu(x)&=(2+\rho)LR,\qquad
 \sum_e\sigma(e)=2\left(\sum_e v_0(e)-QC\right).
\end{aligned}\label{eq:mass}
\end{equation}

\sect{Locating the defect}
Argue by contradiction. Assume $K\le LQ+p$ with $p=(R+s)/2$. For \eqref{eq:dist} take $s=\eta$. For \eqref{eq:half} take $s=0$ if $2f\mid R$, $s=1$ if $R$ is odd, and $s=2$ otherwise. In every case $p$ is integral and $0\le s\le\eta$. We may take $Q\ge0$ since $p<L$. The two regimes below are $R\ge4f^2,\ s>2$ and $s\le2$ chosen as for \eqref{eq:half}. In the first regime $f\ge3$, $p\le13R/24$, $3p/2<\min(R,2(L-p))$ and $p(p-1)<3LR/10$ since $169/576<3/10$. We call this the large-$R$ regime.

Summing over the sizes $k$ of nonempty partial masks on channel 0 with repetitions gives
\begin{equation}
 \sum_e\sigma(e)+\sum_k k(L-k)\le pR,\qquad
 \sum_e\sigma(e)\le p(p-1). \label{eq:waste}
\end{equation}
The first bound follows from \eqref{eq:mass} and $2\binom{k}{2}=Rk-k(L-k)$. The second follows by convexity. For a total size at most $LQ+p$, the largest pair count is obtained from $Q$ full masks and one of size $p$.

\claim{Lemma 2} There is a set $E$ of at most $p$ points containing all partial masks of channel 0 and both ends of every pair with $\sigma(e)>0$.

\proof Write $Q-r$ for the number of full masks on channel 0 and $n$ for the number of large partial masks of sizes $L-a_i>L/2$. Call the remaining nonempty masks small. Put $a=\sum_i a_i$ and let $b'$ be the total size of the small masks. Denote by $V$ the union of the large partial masks, by $J$ their intersection if $n>0$, and by $S$ the union of the small masks. Let $a_x$ sum the $a_i$ of large masks containing $x$ and $b_x$ sum $k-1$ over small masks containing $x$.

We have $r\ge0$, $(n-r)L-a+b'\le p$ and $(a+b')L/2\le pR$ by \eqref{eq:waste}. For $s\le2$ we have $a+b'\le R$. When $s=2$, use that $R$ is even and $k(L-k)\ge(R/2+1)\min(k,L-k)$. In the other regime $a+b'<R+f$. In both cases $b'(\lfloor L/2\rfloor-1)<LR$, so the small masks cover fewer than $C$ pairs. Thus $n\ge r$ by \eqref{eq:mass}. The budget gives $n\le r+1$ since $p+a<2L$.

As $\delta(x)\equiv a_x-b_x\bmod R$, we obtain integers
\begin{equation}
 t_x=\frac{\sigma(x)+2(a_x-b_x)}{R},\quad
 t_x\equiv W(x)/R\pmod 2,\quad \sum_x t_x=2(n-r)L-2a .\label{eq:t}
\end{equation}
The last identity follows from \eqref{eq:mass} on using $(L-a_i)(R-a_i)=LR-a_iR-a_i(L-a_i)$.

\subsect{Equal counts}
If $n=r\ge1$, then $b'<R$. For $s\le2$ this follows from $a+b'\le R$. For large $R$ the small masks must replace at least $\sum_i a_i(2R+1-a_i)$ doubled hits, yet supply at most $b'R/2$. Hence $b'\ge3a$ and $b'\le p+a\le3p/2<R$.

Negative $t_x$ can only equal $-1$ on a set $B\subseteq S$. On $V\setminus S$ we have $t_x\ge1$. By \eqref{eq:t}, $|B|\ge2a+|V\setminus S|\ge L-p$ since $|V|\ge L-a$ and $|S|\le b'\le p+a$. Every point of $B$ lies in at least two small masks, since $2(k-1)<R$ for a single one. Thus $b'\ge2(L-p)$, contradicting $b'\le3p/2$ for large $R$ and $b'<R$ for $s\le2$.

If $n=r=0$, then $b'\le p\le R$. Points with $t_x<0$ again lie in at least two small masks and have $t_x=-1$. There are at most $b'-|S|$ of them. The sum in \eqref{eq:t} is zero. Adjoining to $S$ all points outside $S$ with $\sigma(x)>0$ yields the required $E$.

\subsect{One extra large mask}

Now $n=r+1$ and $a\ge L-p+b'$. For $s\le2$ we have $2b'\le R-L+p=p-1<R$, and in the other range $2b'<R+f-L+p<R$. Thus $t_x\ge0$. We have $t_x\ge1$ on $V\setminus S$ and at positive defect points outside $V\cup S$. With $U=V\cup S\cup\{x:\sigma(x)>0\}$ we obtain
\begin{equation}
                    |U|\le 2(L-a)+b'\le R+s-b'.\label{eq:U}
\end{equation}

\claim{Key step} On $J$ we have $t_x\ge2$.
Indeed $a_x=a>b_x$, so it suffices to exclude $t_x=1$. This would give $0\le\sigma(x)=R-2a+2b_x\le s-2$. The residue $k$ of $W(x)/R$ modulo $2f$ is odd by \eqref{eq:t}. If $k=1$, the distance of $W(x)$ from $2f\Z$ would equal $\eta$, contradicting \eqref{eq:local} summed over pairs through $x$. Thus $k\ge3$. Each $q_i(x)$ belongs to $\frac{kR}{2f}+R\Z$ and is at least $-\sigma(x)$ by \eqref{eq:local}. The negative representative closest to zero has magnitude $(2f-k)R/(2f)\ge R/(2f)>\sigma(x)$. Thus each $q_i(x)\ge kR/(2f)$ and
\begin{equation}
               \mu(x)=\sum_i q_i(x)\ge(3+3\rho/2)R.             \label{eq:heavy}
\end{equation}

Outside $U$ any point $y$ with $\mu(y)>0$ has $\mu(y)\ge R$. All its pairs have zero defect, so the colour degrees are nonnegative integers congruent to $\mu(y)$ modulo $R$. Also $R\mid f\mu(y)$ since $\delta(y)=f\mu(y)$ and only full masks meet this point. For a nonzero residue each colour has at least $R/f$ neighbours. For a zero residue the claim is immediate.

For large $R$ the number of active points outside $U$ is at most $(2+\rho)L-\mu(x)/R$ after deducting the mass at $x$ in \eqref{eq:mass}. At most $R+f-1$ other points lie in $U$. Since $\mu(e)\le1+\sigma(e)/(2f)$ and $\sigma(x)\le f-2$, we obtain
\[
\begin{aligned}
 \mu(x)&\le R+f-1+(2+\rho)L-\mu(x)/R+\sigma(x)/(2f)\\
       &\le(3+\rho)R+f-3/2-3/(2f)<(3+3\rho/2)R .
\end{aligned}
\]
The second line uses \eqref{eq:heavy} and $R/(2f)\ge2f$. This contradicts \eqref{eq:heavy}.

For $s\le2$ the only possibility is $s=2$, $R=2m$, $\sigma(x)=0$, $a=m$, $b'=0$, since $b_x<b'$ if $b'>0$. Each $y\in V$ of zero defect satisfies $2a_y\equiv0\bmod R$, hence lies in $J$ and satisfies \eqref{eq:heavy}. Each active point of zero defect outside $V$ has $\mu(y)\ge R$ as above. At most $R$ points have positive defect. Indeed, charge one unit of $t_y$ to each point of $V$. Positive defect on $J$ requires a second unit. Each positive defect point outside $V$ also costs one unit. Their number is at most $2(L-a)-|J|=R+2-|J|$. For $n=1$ we have $|J|=m+1\ge2$. For $n\ge2$, using $|V|\le R+2$ and $nL-a\le(n-1)|V|+|J|$ gives $|J|\ge m+2-n\ge2$.

Every pair through $x$ has zero defect. Counting coloured neighbours and subtracting the mass of $x$ itself in \eqref{eq:mass} gives
\[
           \mu(x)\le R+(2+\rho)L-\mu(x)/R
           \le (3+\rho)R-1-\rho/2,
\]
contradicting \eqref{eq:heavy}. This proves $t_x\ge2$ on $J$.

\claim{Number of large masks} We may now count $J$ twice in \eqref{eq:U}, so $|U|+|J|\le2(L-a)+b'$. For $n\ge2$, summing the large mask sizes gives
\[
 nL-a\le(n-1)|V|+|J|,\qquad a-b'\le(n-2)(|V|-L).
\]
Thus $|V|>L$. For $s\le2$, \eqref{eq:U} would force $b'=0$ and $|V|-L\le1$, contradicting $a\ge n$.

For large $R$ sum the actual pair counts of the large masks. Since $W(e)\ge0$, we have $2v_0(e)\le2f+\sigma(e)$. Hence
\[
 nLR-(2R+1)a\le\sum_i(L-a_i)(R-a_i)
 \le f|V|(|V|-1)+pR .
\]
Using $a,|V|\le R+f$ and $p\le(R+f)/2$ and dividing by $LR$ yields
\[
 n < f(1+f/R)^2+\tfrac52(1+f/R)<f+4 ,
\]
since $f/R\le1/(4f)$. For $n\ge2$ this would give
\[
 (R+2-f)/2\le a-b'\le(n-2)(|V|-L)\le(f+1)(f-1)=f^2-1 ,
\]
which is impossible for $R\ge4f^2$. Hence $n=1$ and $J=V$ has $L-a$ points. Take $E=U$ since $|U|\le L-a+b'\le p$.\qed

\sect{Excluding small support}
Let $R\ge3$. Call a point outside $E$ common if the common residue of its colour degrees modulo $R$ is nonzero. Each colour has degree at least $w=R/f$ there, as in Lemma 2. Write $c$ for the number of such points. At residue zero each positive degree is at least $R$. Let $p_i$ count points outside $E$ of residue zero with positive degree in colour $i$. A point may count for several colours. With $\ell=L-c$, $P=\sum_i p_i$ and $D=\sum_{x\in E}\mu(x)$,
\begin{equation}
 RP+D\le (2R+w)\ell,\qquad D\ge\sum_i p_i(\ell-p_i)_+. \label{eq:common}
\end{equation}
The first bound deducts at least $cgw$ from the mass in \eqref{eq:mass}. Each of the $p_i$ points has at most $c+p_i-1$ neighbours of colour $i$ outside $E$. Pairs reaching $E$ contribute one each to $D$. Inside $E$ the sum $\sum_i q_i(e)=\mu(e)$ is nonnegative although individual terms may be negative. This gives the second bound and $\ell\ge0$.

\claim{A common point} If $c>0$, select at one such point edges of total weight $w$ in each colour, each edge of weight at most one. Neighbour sets in different colours are disjoint. Excluding the other common points and $E$ gives
\[
           \sum_i\min(p_i,w)\ge gw-c+1-p=R+w+\ell-p .
\]
For $y\ge0$,
\[
  yR+y(\ell-y)_+\ \ge\ \min(y,w)\,[R+(\ell-w)_+] .
\]
This is immediate for $y\le w$. If $w<\ell$, concavity reduces $[w,\ell]$ to the endpoints. At $y=\ell$ the difference is $(\ell-w)(R-w)\ge0$. Monotonicity of $yR$ covers the rest. By \eqref{eq:common}, with $X=R+\ell-w>0$,
\[
 \begin{aligned}
 p &\ge R+w+\ell-\frac{(2R+w)\ell}{R+(\ell-w)_+}\\
   &\ge X-2R+w+\frac{(2R+w)(R-w)}X\\
   &\ge R\left[2\sqrt{(2+\rho)(1-\rho)}-2+\rho\right].
 \end{aligned}
\]
The bracket is concave on $[0,1/2]$, hence at least $\sqrt5-3/2>2/3$. Yet $p/R\le2/3$ except at $s=2,R=4$ with $2f\nmid4$. Then $f\ge3$ and the bracket exceeds $3/4=p/R$ at both ends of $[0,1/3]$.

\claim{No common point} If $c=0$ and $p_i>0$, then $p_i\ge L-p$ since a point needs $R$ distinct neighbours. The total degree of colour $i$ is $LR/f$. Outside $E$ we have at least $p_iR$ and in $E$ at least $p_i(L-p_i)_+$ additional ends of coloured pairs arriving from outside. Thus negative parts on $E$ must account for at least
\[
 p_iR+p_i(L-p_i)_+-LR/f\ \ge\ LR(1-1/f)-p(p-1).
\]
The left side is nondecreasing for integral $p_i$. By \eqref{eq:local} and \eqref{eq:waste} all negative parts together cost at most $2p(p-1)$. For large $R$ or $s=0$ we have $p(p-1)<3LR/10$, while for $s=1$ we have $p(p-1)=(R^2-1)/4$. In both cases $LR/2-p(p-1)>2p(p-1)/3$. For $s=2,R=2m,m\ge3$ each colour costs at least $m^2>2m(m+1)/3$. For $m=2$ use $f\ge3$, giving at least $40/3-6>4$. Thus at most two colours occur outside the interior of $E$.

At least $g-2$ colours have their entire mass inside $E$. For each pair $\sum_i(q_i(e))_+\le\mu(e)+\sigma(e)\le1+(1+\rho/2)\sigma(e)$. Therefore
\[
 (1-\rho/2)LR\le\binom p2+(1+\rho/2)p(p-1)
 \le(7/4)p(p-1).
\]
This is impossible since $p(p-1)\le3LR/10$ in these cases. For $s=2$ use $(m+1)/(4m+2)\le3/10$.

\subsect{Masks of size at most three}
For $L=3$ we have $s=p=2$. For any two colours, $z_i-z_l$ has even degrees and hence cannot be odd on exactly two distinct pairs. For $n=r=0$ partial masks are singletons, so \eqref{eq:mass} gives zero defect everywhere. Each colour has $3/f$ pairs, forcing $f=3$ and one pair per colour, contrary to parity.

In the other branch of Lemma 2 the only partial mask is a pair $A$. Since $|E|\le2$, all the defect is on $A$ and equals two. Put $w_i=z_i(A)$ and $j=\delta(A)+1$. Then $\sum_i w_i=2j$ and $0\le j\le f$ since $v_0(A)\ge1$. The largest $f$ entries sum to at most $j+1$ since the smallest $f+1$ sum to at least $j-1$. Outside $A$ the number of pairs of colour $i$ is $e_i=(3-j)/f+w_i$ by \eqref{eq:mass}. Two colours with $e_i=e_l=1$ are impossible since $w_i=w_l$.

For $f\ge4$ integrality forces $j=3$, $w_i=e_i\ge0$. Their sum is six. For $f\ge5$ the largest $f$ sum to at least five, and for $f=4$ there would have to be six ones. For $f=3$, either $j=0$ or $j=3$. In the first case $W(A)=0$, so all $w_i=0$ by equality of averages and all $e_i=1$. In the second, the $e_i=w_i$ sum to six and the largest three sum to at most four, forcing at least two ones. For $f=2$, we have $j=1$, $\sum_i e_i=7$ and the largest two $e_i$ sum to at most four. If at most one entry is one, the sorted list is $(0,1,2,2,2)$. The difference of the first two colours is then odd on $A$ and exactly one other pair. This proves Theorem 1.\qed

\sect{From multiplicities to schedules}
We give the realization tools also for sets larger than pairs. Fix $2\le t<L$. For $0\le j\le t$ put
\[
 C_j=\binom{L-j}{t-j},\qquad D_j=\binom{d-j}{t-j}.
\]
\claim{Lemma 3} Let $G(T)$ be a bounded nonnegative integer multiplicity on the $t$-sets, equal to a constant $z>0$ outside a family of exceptions. Each $(t-1)$-set lies in $O(1)$ exceptions. Only $O(1)$ exceptions have multiplicity below $z$. For sufficiently large $d$ there is a multiset of size-$L$ masks in which each $T$ occurs $G(T)$ times if and only if
\begin{equation}
          C_j\mid\sum_{T\supseteq A}G(T)\qquad (|A|=j<t).         \label{eq:div}
\end{equation}
The threshold is uniform for fixed $t,L$, a fixed multiplicity bound and fixed constants in the two $O(1)$ conditions.

\proof Necessity follows by counting masks through $A$. For a simple hypergraph in which each $(t-1)$-set lacks $O(1)$ extensions, apply Theorem 1.4 of Keevash \cite{keevash} with parameters $q=L$, $r=t$, $n=d$. For any bounded number of such sets the common neighbourhood has size $d-O(1)$, and the density is $1-O(1/d)$. Typicality in Definition 1.3 of that paper holds with error $O(1/d)$. Thus \eqref{eq:div} suffices for large $d$.

Choose $d'\ge d$ with $d'-d<L!$ and $d'\equiv L\bmod L!$. The complete hypergraph on $d'$ points satisfies \eqref{eq:div} since $(t-j)!C_j$ divides $L!$. This gives a Steiner system $S(t,L,d')$. Keep the blocks entirely on the old points, also removing blocks meeting an exceptional $T$ with $G(T)<z$ in all $t$ points. Each old $(t-1)$-set and a new point determine just one block. Thus only $O(1)$ blocks through it are removed. Subtract $z-1$ copies of the resulting packing. Multiplicities remain nonnegative, \eqref{eq:div} is preserved, and now each $(t-1)$-set has just $O(1)$ extensions of multiplicity other than one.

Freeze the family $\mathcal E$ of edges of multiplicity other than one. For each edge $T$ of multiplicity $v>1$, list $v-1$ copies of $T$. Each $j$-set $A$, $j<t$, occurs in at most $K_0 d^{t-1-j}$ entries for a constant $K_0$, by counting extensions to $t-1$ points. Extend each entry to a block of size $L$ so that every other $t$-set in the block lies outside $\mathcal E$ and has not appeared in earlier blocks of the list.

Let $b(A)$ count blocks of the list chosen so far that contain $A$. Choose successive constants $B_j\ge K_0+1$ so large that
\[
 \sum_{j=1}^{t-1}\binom L{j-1} L B_{j-1}/B_j<1/4 .
\]
Maintain $b(A)\le 2B_j d^{t-1-j}$ for $|A|=j<t$. Add points to the current $T$ one by one. For each $(j-1)$-set $A$ of points already chosen, forbid $x$ with $b(A\cup\{x\})\ge B_j d^{t-1-j}$. Summing degrees excludes at most $2LB_{j-1}d/B_j$ points for this $A$, hence fewer than half overall. For each $(t-1)$-set also forbid completion to a member of $\mathcal E$ or to an edge used earlier on the list. This excludes $O(1)$ more points by the bound on $b$ at level $t-1$. Skip points already chosen.

An occurrence of $A$ is forced if $A\subseteq T$. There are at most $K_0d^{t-1-j}$ such occurrences. Just before the last unforced one the count was below $B_jd^{t-1-j}$, as tested when the last new point of $A$ was added. This and the subsequent forced increments prove the invariant. Level zero follows from the length of the list. Subtracting these blocks leaves a simple hypergraph satisfying \eqref{eq:div}, with only $O(1)$ missing extensions per $(t-1)$-set. Apply the first step of the proof.\qed

\claim{Lemma 4} Let $N,w\in\Z_{\ge1}$. Channel $i$ has $m_i$ jobs. A simple conflict graph on jobs has maximum degree $\Delta$. We can use $N$ rounds with at most one job per channel and at most $w$ jobs per round, avoiding all simultaneous conflicts, if
\begin{equation}
      \max_i m_i\le N,\qquad \sum_i m_i\le Nw,\qquad N\ge2w\Delta .\label{eq:schedule}
\end{equation}

\proof Ignore empty channels. Starting with singleton channels, merge any two groups whose combined job count is at most $N$, until no such pair remains. At most one final group has size $\le N/2$. Allocate consecutive positions of the cyclic list $1,\ldots,N,1,\ldots$ to groups without gaps. Each group occupies distinct rounds, each round at most $w$ positions.

Place the smallest group arbitrarily. Match each subsequent group of size $m>N/2$ to its positions. A job loses at most $\Delta$ positions to previously placed neighbours. A position forbids at most $(w-1)\Delta$ jobs. Every nonempty set of at most $m-\Delta$ jobs has at least that many available positions. A larger set has all positions, since $m-\Delta\ge(w-1)\Delta$. Apply Hall's theorem.\qed

\claim{Patterns with zeros} In Lemma 3 the number of masks containing a specified set $A$ of $j<t$ ones is $\sum_{T\supseteq A}G(T)/C_j=\Theta(d^{t-j})$, since only $O(1)$ multiplicities decrease. Only $O(d^{t-j-1})$ masks contain a specified additional point. Discarding masks that meet any of the $t-j$ zero positions leaves $\Theta(d^{t-j})$ readings uniformly over patterns. A point occurs in $O(d^{t-1})$ masks. With a fixed number of channels the mask intersection graph therefore has $\Delta=O(d^{t-1})$.

\sect{Constructions attaining the bound}
\par\noindent\textit{Proof of Theorem 2.}\enspace Write $K_S$ for the complete graph on $S$ and $K_d$ for that on $[d]$. Start each channel at multiplicities $fK_d$ and describe the changes for full masks. They involve only a bounded number of points. By \eqref{eq:params} and Lemma 3 it suffices to check divisibility of the degree changes by $R$ and of the edge count change by $C$.

\subsect{Full masks and zero}
Choose two disjoint $L$-sets. Within both, reduce multiplicities on channel 0 by $f$ and raise them on every other channel by one. Both divisibilities hold. The mask counts are $fM-2f=Q+1$ and $fM+2=N$. The minimum sum on $f+2$ channels is $(f+1)^2$ on changed pairs and $f(f+2)$ elsewhere. Lemma 4 with $w=b$ supplies a schedule since $N=\Theta(d^2)$ and $\Delta=O(d)$. The previous section covers patterns with zeros. Thus $K_F=L(Q+1)$, since \eqref{eq:half} forces the cost above $LQ$ and it is a multiple of $L$.

\subsect{The divisible case}
Let $R=2fa$, $a\ge1$, $k=fa+1$. Take disjoint $k$-sets $A,B$ and $ga$ fresh centres $x_{ij}$ for $1\le i\le g$, $1\le j\le a$. Assign each centre a distinct pair from $A\times B$, possible since $k^2-ga=f^2a^2-a+1>0$. Join the centre to all of $A\cup B$ except the endpoints of its assigned pair and include the pair itself. These graphs have $L$ edges each, with no repetitions. Write $H_{uj}$ for the entire graph at $x_{uj}$, including the assigned pair. Put $H=\bigcup_{u,j}H_{uj}$ and $H_i=\bigcup_{u\ne i}\bigcup_j H_{uj}$. For the full masks prescribe
\[
 G_0=f(K_d-H)+K_B-K_A,\qquad G_i=fK_d+H_i\quad(1\le i\le g).
\]
Each small graph has degree one on $A\cup B$. Thus $H_i$ is $R$-regular on $2k+2fa=2L$ points and has $2C$ edges. In $G_0$ the multiplicities are nonnegative. The degree changes are $-fga-fa=-(f+1)R$ on $A$, $-fga+fa=-fR$ on $B$ and $-fR$ at the centres. The edge count decreases by $fgaL=gC$.

Add one mask $A$ to the $Q$ full masks on channel 0, restoring $K_A$. On each pair of $H$ the sorted profile consists of $0,f$ and $2f$ copies of $f+1$. Its minimum surviving sum is $f+f(f+1)=f(f+2)$. Outside $H$ every channel contributes at least $f$. Schedule as above since $Q+1\le N$. The cost $LQ+k$ and \eqref{eq:half} prove \eqref{eq:iff}.

\subsect{All residue classes for a large mask limit}
For $a\ge g(2f+4)$ write
\[
 \begin{gathered}
 R=2fa+c-h,\qquad 0\le c\le f,\quad 0\le h<f,\quad ch=0,\\
 k=fa+1+c=1+(R+\eta)/2,\qquad b'=k-2h,\qquad e=2f^2.
 \end{gathered}
\]
We have $R\ge2fg(2f+4)-f+1\ge4f^2$. Choose disjoint sets $A,B,X_1,\ldots,X_g$ of sizes $k,b',a,\ldots,a$. The three types of pairs below give the following changes on channels 0 and $i>0$, before corrections within $A,B$.
\[
\begin{array}{lrr}
\toprule
\text{Pair type} & 0 & i>0\\ \midrule
\text{Ordinary of colour }j & -f & \ind_{\{i\ne j\}}\\
\text{Two omissions} & -(f-1)&\ind_{\{i\ge3\}}\\
\text{Common} & -f & 1\\ \bottomrule
\end{array}
\]

\claim{Ordinary edges} Within each $X_j$ form a graph of colour $j$ by joining each point on a circle to its $e/2$ neighbours on either side. We have $e<a$. Join $A$ to $X_j$ in colour $j$. For $j=1,2$, at each point of $A$ omit a group of $h$ successive points from a continuously advancing cyclic list of $X_j$. Each $x\in X_j$ has $p_x\le\lceil hk/a\rceil\le hf+1$ omissions since $h>0$ forces $c=0$. Set $p_x=0$ for $j>2$.

For each $x\in X_j$ join it in colour $j$ to all of $B$ except a group of size $e+2+c-h-p_x$. Take successive groups from a cyclic list of $B$, separately for each $j$. The ordinary degree at $x$ is $e+k-p_x+b'-(e+2+c-h-p_x)=R$. Let $t_{yj}$ count omissions of $y\in B$ by $X_j$. Then
\begin{equation}
 1\le t_{yj}\le2f+3. \label{eq:omit}
\end{equation}
Each group size lies between $f^2+2$ and $2f^2+f+2$. We have $b'\ge fa-2f+3\ge4fa/5$, enough for each group and also for $b'\ge2h^2$. Omission counts differ by at most one. Their mean is at least $a(f^2+2)/(fa+f+1)\ge1$ and at most
\[
 \frac{a(2f^2+f+2)}{fa-2f+3}\le2f+3 ,
\]
since $(2f-2)a\ge4f^2-9$.

\claim{Pairs between $A$ and $B$} For $h>0$ join each point of $A$ to the next $h$ points of $B$ by edges with two omissions. The same cyclic assignment gives degree $d_y\le\lceil hk/b'\rceil\le h+1$ at $y$, since $2h^2\le b'$. Put $d_y=0$ for $h=0$. If $c>0$ then $k=b'$ and we add $c$ edge-disjoint cyclic perfect matchings as common pairs.

\claim{Completions inside $B$} A loopless multigraph realises nonnegative integer degrees of sum $2m$ and maximum at most $m$. For $m>0$ write each point in one consecutive run of the required length on a circle of $2m$ positions and pair opposite positions. For $m=0$ use the empty graph.

On channel $i>0$ the degree increase is zero on $X_i$ and $R$ on other $X_j$. On $A$ it is $2fa-h+c=R$. For $i=1,2$ we lose $h$ counted ordinary edges, and for $i\ge3$ we lose $2h$ and recover $h$. The shortfall from $R$ at $y\in B$ is
\[
 s_i(y)=\sum_{j\ne i}t_{yj}-h-\ind_{\{i\ge3\}}d_y.
\]
By \eqref{eq:omit}, $1\le s_i(y)\le2f(2f+3)$ since $2h+1\le2f-1$. The sum is even because the target increment is $R$ on $k+b'+2fa=2L$ points. It is at least $b'\ge 4fa/5\ge4f(2f+3)$. We may add the requisite multigraph. This channel gains $LR=2C$ edges in total.

On channel 0 reduce each multiplicity within $A$ by one more. The degree decrease on $A$ is
\[
 f(ga-2h+c)+(f-1)h+k-1=(f+1)R .
\]
At the centres the decrease is $fR$. On $B$ we seek a decrease of $fR$ except on a chosen $h$-set $B_0$, where it should be $(f-1)R$. Subtracting the target decrease from the current one gives the degrees to add within $B$,
\[
 s_0(y)= f\left(a+h-\sum_j t_{yj}\right)+(f-1)d_y+\ind_{\{y\in B_0\}}R .
\]
We have $fg\le f[a-g(2f+3)]\le s_0(y)\le4fa$ since $a\ge g(2f+4)$, $h<f$, $d_y\le f$ and $R\le2fa+f$. The sum is at least $b'fg\ge8fa$ as $fg\ge10$. This covers twice the maximum. The target decrease in the degree sum is
\[
 [f(k+b'+ga)+k-h]R=[f(2L+a)+k-h]R=gLR.
\]
Hence the sum of the corrections is even and the multigraph exists. Multiplicities remain nonnegative and the edge count drops by $gC$.

\claim{Coverage} Add mask $A$ on channel 0. This restores multiplicity $f$ within $A$. Ordinary pairs have the earlier profile of pairs in $H$. For pairs with two omissions the smallest sum is $1+2f+(f-1)(f+1)=f(f+2)$, and for common pairs it is $(f+1)^2$. Other pairs have at least $f$ on every channel. Degree changes for full masks are multiples of $R$. Lemmas 3 and 4 yield $Q$ full masks on channel 0 and $N$ on every other channel, with room for $A$ and coverage of patterns with zeros as before. The cost $LQ+k$ attains \eqref{eq:dist}, proving \eqref{eq:price}. In both constructions using $A$ as a reading, include it in the conflict graph. Channel 0 has $Q+1\le N$ readings, and the maximum degree remains $O(d)$.\qed

\sect{The order of excess cost for arbitrary interaction strength}
We change the optimisation problem. The round count is now variable. Fix $2\le t<L$, $b\ge1$ and $1\le s\le b$. In each round we may order the channels arbitrarily and split them into at most $s$ nonempty segments. Each segment starts and ends at zero. Consecutive masks within a segment are joined by a direct change of at most $L$ bits. Masks in the same round are disjoint, so adjacent sizes in a segment sum to at most $L$. We charge pulses to the channel making the reading. Each reading, including one in a singleton segment, satisfies $0\le l_i\le L$.

For a nonempty family of nonempty sets $J$ of surviving channels we require at least $\lambda_J\ge1$ occurrences of every pattern on every $t$-set within $J$. Requirements are integers. The feasible hit profiles for one pattern form the set
\[
 \calV=\{v\in\Z_{\ge0}^b:\ \sum_{i\in J}v_i\ge\lambda_J\ \ (\forall J)\}.
\]
Use $C_\ell,D_\ell$ from Section 5. Write
\[
 C=C_0,\quad D=D_0,\quad M=D/C,\quad w=\lfloor(b+s)/2\rfloor,\quad
 \tau(x)=\max\left\{\max_i x_i,\frac{\sum_i x_i}{w}\right\}.
\]
Minimise $F=cN+\sum_i e_iI_i$, where $I_i$ counts pulses on channel $i$ and prices $c,e_i$ are nonnegative rationals. All model parameters except $d$ are fixed.

\claim{Profile assumption} There exist nonnegative rational $q_i$ and a vector $z\in\calV$ with positive entries such that
\begin{equation}
 \sum_{i\in S} q_i\le c\quad(|S|\le w),\qquad q\cdot z=c\tau(z),
 \qquad p_i=Le_i+q_i>0. \label{eq:dual}
\end{equation}
Also $z$ uniquely minimises $p\cdot v$ over $\calV$. Scale all prices together to make the $p_i$ integral. To check uniqueness one may cap entries at $\max_J\lambda_J$, since truncation preserves feasibility and strictly reduces the price whenever it changes anything.

For example, take all groups of $h$ channels, $1\le h<b$, with $\lambda_J=hy$ for an integer $y\ge1$. The unique minimum-sum profile is $(y,\ldots,y)$. Summing the requirements gives the lower bound $by$. At equality all group sums coincide, so compare groups differing in one channel. To optimise the round count take $c=w,q_i=1,e_i=0$.

\claim{Theorem 3} Under the assumptions above let $F_*$ be the minimum price and set $F_0=M p\cdot z$. Consider the failures
\begin{equation}
 C_\ell\nmid z_iD_\ell\qquad(0\le\ell<t,\ 1\le i\le b). \label{eq:fail}
\end{equation}
\begin{enumerate}
\item Always $F_*\ge F_0$. If there is a failure, let $j$ be the largest failing order. Then $F_*-F_0=\Theta(d^j)$ for sufficiently large $d$. For $j=0$ the difference is positive and bounded.
\item In the absence of divisibility failures the excess is bounded for sufficiently large $d$. It vanishes if and only if $c=0$ or $M\tau(z)$ is integral.
\item On classes with no positive-order failure the excess is eventually periodic with period dividing $w(L)_{\underline t}$, where $(x)_{\underline j}=x(x-1)\cdots(x-j+1)$. A finite problem in each class determines the eventual values.
\end{enumerate}

\subsect{Accounting for deviations}
In a round with mask sizes $l_i$ the vector $(l_i/L)_i$ lies in $[0,1]^b$ and has sum at most $w$. Pair adjacent positions disjointly in each segment, leaving at most one singleton per segment. The maximum of the linear functional $q$ on this region is the sum of the $w$ largest $q_i$, at most $c$. Let $v(T)$ count all-one hits on $T$. Expansion gives
\begin{equation}
\begin{aligned}
 C(F-F_0)
&= C\sum_{\text{rounds}}\left(c-\sum_i q_i l_i/L\right)\\
&\quad+\sum_{\text{masks }(i,l)}p_i\left(Cl/L-\binom lt\right)
 +\sum_T p\cdot(v(T)-z).
\end{aligned}\label{eq:excess}
\end{equation}
All terms are nonnegative. A changed profile costs at least one by uniqueness and integrality. A mask of size $0<l<L$ costs at least $1/L$ in the second sum since $\binom lt/l<C/L$ and multiplying the parenthesis by $L$ gives an integer.

If $G_i(T)$ counts only full masks, the number of $T$ with any discrepancy $G_i(T)\ne z_i$ is at most
\[
 C(F-F_0)\left(1+L\binom{L-1}t\right).
\]
Indeed such a set has a changed profile or lies in a partial mask. At a failure of order $j$ on channel $i$ every $j$-set must lie in such a $T$, or \eqref{eq:div} fails. At least $\binom dj/\binom tj$ changed sets are needed. This proves the lower bound even for $j=0$.

\subsect{Repairing divisibility failures}
\claim{Lemma 5} Start with constant integer multiplicity $z_*>0$ on all $t$-sets of one channel. Let $j$ be the highest failing order. For large $d$ we can enforce \eqref{eq:div} by increases alone of total size $O(d^j)$, keeping multiplicities bounded and changing only $O(1)$ extensions of each $(t-1)$-set.

\proof Set $R_0=(L!)^3$. Choose $P>t$ from a bounded list so that for each prime $p\le L$ we have
\[
 P\equiv d\pmod{R_0},\qquad \nu_p(P-i)\le\nu_p(d-i)\qquad(0\le i<t).
\]
Here $\nu_p$ denotes the exponent of $p$ in the prime factorisation. For $E=\nu_p(R_0)$ we have $p^E>t$, since $m=\lfloor L/p\rfloor\ge1$ gives $p^E\ge p^{3m}\ge p(m+1)>L$. At most one index $i$ satisfies $p^E\mid d-i$. In that case impose $P-i\equiv p^E\bmod p^{E+1}$. The other valuations are already fixed modulo $p^E$. The Chinese remainder theorem yields a choice from a bounded list.

For $j>0$ choose a positive index $\mu\equiv1\bmod R_0$ divisible by the parts of the numbers $\binom{P-\ell}{j-\ell}$ supported on primes larger than $L$, for $0\le\ell\le j$. Fix it for each $P,j$. The numbers
\begin{equation}
 n_\ell=\mu\frac{\binom{d-\ell}{j-\ell}}{\binom{P-\ell}{j-\ell}}\qquad(0\le\ell\le j) \label{eq:blocks}
\end{equation}
are integers by comparing valuations of successive factors for small primes and by the choice of $\mu$ for large ones. These are the divisibility conditions for a $j$-$(d,P,\mu)$ design in which each $j$-set occurs in $\mu$ blocks of size $P$. For $j\ge2$ apply Lemma 3 with parameters $j,P$ for large $d$. For $j=1$ concatenate $\mu$ copies of the list of points and split it into groups of $P$, since $P\mid\mu d$. For $j=0$ use one $P$-set and $n_0=1$.

In each block increase the multiplicity of every contained $t$-set by $\beta\in[0,R_0-1]$ with $\beta\equiv-z_*\bmod R_0$. There are $O(d^j)$ blocks. Each $(t-1)$-set lies in at most $\mu$ blocks, or at most one if $j=0$. This gives the claimed bounds.

We have $\binom{P-\ell}{t-\ell}\equiv D_\ell\bmod C_\ell$, since $(t-\ell)!C_\ell$ divides $L!$. For $\ell>j$ each block thus contributes a multiple of $C_\ell$, since $C_\ell\mid z_*D_\ell$. For $\ell\le j$ each $\ell$-set lies in $n_\ell$ blocks by double counting. Its final degree modulo $C_\ell$ is
\[
 z_*D_\ell(1-n_\ell).
\]
Take a prime power $p^\alpha$ exactly dividing $C_\ell$ but not dividing $z_*D_\ell$. Then
\[
 \nu_p((d-\ell)_{\underline{t-\ell}})<\alpha+\nu_p((t-\ell)!)\le\nu_p(L!).
\]
The initial product of $j-\ell$ factors also has valuation below $\nu_p(L!)$. This product and its counterpart for $P$ agree modulo $p^{3\nu_p(L!)}$. Cancelling the common power of $p$ leaves an invertible denominator, so their ratio is one modulo $p^\alpha$. Together with the choice of $\mu$ this gives $n_\ell\equiv1\bmod p^\alpha$ in \eqref{eq:blocks}. This is immediate for $j=0$. Hence all required divisibilities hold.\qed

\subsect{Realising the upper bound}
Apply Lemma 5 separately to channels with a failure and Lemma 3 to every channel. This gives $m_i=z_iM+O(d^j)$ full masks, where $j$ is the largest order over all channels. With no failure we get exactly $z_iM$. Increasing multiplicities preserves the all-one requirements. Section 5 supplies the other patterns.

Take $N=\lceil\tau(m)\rceil=\Theta(d^t)$ rounds. In Lemma 4 we have $\Delta=O(d^{t-1})$. Up to $w$ occupied channels can be separated using $s-1$ singleton segments and alternate positions of the last segment. Fill other positions with zeros. By \eqref{eq:dual} this costs $F_0+O(d^j)$, or in the absence of failures exactly
\[
 F_0+c\big(\lceil M\tau(z)\rceil-M\tau(z)\big).
\]
This is the construction cost. We do not assume the whole rounding surcharge is necessary. This proves the first two parts of Theorem 3. For necessity, zero excess in \eqref{eq:excess} forces $v(T)=z$ for every $T$ and excludes nonempty partial masks. All divisibilities hold, $m_i=Mz_i$, and the remaining surcharge equals $c(N-M\tau(z))$. If $c>0$, then $N=M\tau(z)$.

\sect{Finite description and periodicity}
On classes without a positive-order failure there is a computable bound $B$ on the excess for large $d$. When only order zero fails, Lemma 5 needs just one block of size $P\in[t+1,t+L!]$ congruent to $d$ modulo $L!$, with $\beta\equiv-z_i\bmod L!$, $0\le\beta<L!$. Thus the full mask count on each channel exceeds $z_iM$ by at most $H=L!\binom{t+L!}t/C$. One may take
\[
 B=1+c(1+bH)+LH\sum_i e_i .
\]
For a plan with $F-F_0\le B$ record the following data up to relabelling of points.
\begin{enumerate}
\item Let $X$ be the union of all $T$ with a changed profile and all nonempty partial masks. By \eqref{eq:excess}, $|X|\le tCB+(L-1)LCB$.
\item Record the $a\le LCB$ rounds containing such masks. Keep channel order, segment boundaries, zeros and the actual partial masks on $X$. For full masks record only slots, numbering $u_i$ on channel $i$. Check disjointness of partial masks and adjacent size constraints.
\item For $t$-sets $T\subseteq X$ choose $v(T)\in\calV$ with $p\cdot v(T)\le p\cdot z+CB$. Elsewhere $v(T)=z$. Require $G_i(T)\ge0$ after subtracting partial mask hits. For every $A\subseteq X$, $|A|=\ell<t$, including the empty set, check
\begin{equation}
 C_\ell\mid z_iD_\ell+\sum_{\substack{A\subseteq T\subseteq X\\ |T|=t}}(G_i(T)-z_i). \label{eq:template}
\end{equation}
For $\ell>0$ we also need $C_\ell\mid z_iD_\ell$, since sets outside $X$ have unchanged degree.
\item The right side of the divisibility in \eqref{eq:template} for the empty set, divided by $C$, gives the full mask count $m_i$. Reject $m_i<u_i$. Charge $Lm_i$ pulses plus the sizes of partial masks on channel $i$. For large $d$ the shortest realisation of this description uses
\begin{equation}
 N=a+\lceil\tau(m-u)\rceil. \label{eq:length}
\end{equation}
\end{enumerate}
Remaining rounds have at most $w$ full masks and at most one per channel, so \eqref{eq:length} is a lower bound. Conversely, Lemma 3 realises the prescribed multiplicities. Fill the distinguished slots successively with full masks avoiding points already occupied in their round. There are $\Theta(d^t)$ choices per channel counted with multiplicity, and a bounded number of points rules out $O(d^{t-1})$. Schedule the rest by Lemma 4 as in Section 7. Section 5 covers patterns with zeros. There are finitely many descriptions since $p_i>0$ and all deviations are bounded. Hence a common realisation threshold exists.

Increasing $d$ by $w(L)_{\underline t}$ preserves all $D_\ell\bmod C_\ell$ since $(t-\ell)!C_\ell$ divides $(L)_{\underline t}$. The increase in $M$ is an integer multiple of $w$. For a fixed description the terms of the maximum in \eqref{eq:length} are affine in $M$. Eventually the largest slope $\tau(z)$ wins, breaking ties by the largest intercept. The increase in $M$ times $\tau(z)$ is integral, so even after rounding the price increases by exactly the increase in $F_0$ by \eqref{eq:dual}. Taking the minimum over the finite list yields eventual periodicity and proves Theorem 3.\qed

\subsect{A period depending on the profile}
It suffices to preserve the residues of $z_iD_\ell$ modulo $C_\ell$ and, for $c>0$, the fractional part of $M\tau(z)$. Let $H_0$ be the reduced denominator of $\tau(z)/C$ for $c>0$ and one for $c=0$. Using the periods of binomial coefficients \cite{kwong}, put
\[
 n_\ell=\frac{C_\ell}{\gcd(C_\ell,z_1,\ldots,z_b)},\qquad
 \Pi(n,r)=n\prod_{p\mid n,\ p\ {\rm prime}}p^{\lfloor\log_p r\rfloor}.
\]
A sufficient period is
\[
 P=\operatorname{lcm}\big(\Pi(H_0,t),\,\Pi(n_\ell,t-\ell)\ (0\le\ell<t)\big).
\]
Indeed $k\binom{\Pi}{k}=\Pi\binom{\Pi-1}{k-1}$ gives $n\mid\binom{\Pi}{k}$ for $1\le k\le r$. Vandermonde's identity preserves the required residues. In particular the change of $Mz_i$ is integral on each channel. For a fixed description once the winning slope is fixed, the change before rounding is integral for $c>0$ and immaterial for $c=0$. Since $H_0\mid wC$, $n_\ell\mid C_\ell$ and $\Pi(n,r)/n\mid r!$, we have $P\mid w(L)_{\underline t}$. For $b=s=1$, $t=3$, $L=6$, $z=1$, $c=q=1$, $e=0$ we obtain 40 in place of 120.

\subsect{Two boundary examples}
In both examples $t=2$, $L=3$, $b=3$, $s=1$ and $w=2$. Each singleton channel has demand one. Only the stated requirements apply.

\claim{Tied profiles} Add demand six for the entire triple. For $c=2$, $e=(0,0,0)$ and $q=(1,1,1)$ two of the minimisers $(1,3,2)$ and $(2,2,2)$ both have $\tau=3$. When $d\equiv0\bmod6$ the first fails point divisibility and the second meets every divisibility test. For the latter, Lemmas 3 and 4 give exactly $3M$ rounds and cost $6M$ for large $d$. The lower bound from identity \eqref{eq:excess} still holds for a tie, but choosing the first profile to predict a linear loss would be incorrect.

\claim{Paying less than the rounding charge} Replace the triple requirement by demand three for each of $\{1,2\}$ and $\{1,3\}$. With $c=4$, $e=(1,0,0)$ and $q=(2,2,2)$ we have $p=(5,2,2)$. For $v_1=1$ both remaining entries are at least two. For $v_1\ge2$ the profile costs at least 14. Thus $z=(1,2,2)$ is the unique optimum and $F_0=13M$.

For large $d\equiv3\bmod12$ the number $M$ is odd. Rounding costs two. Place 1, 2 and 2 copies of the same triple system from Lemma 3 on the respective channels. Add one of its blocks to the first channel and remove one copy of this block from each remaining channel. On each pair within the block the profile $(2,1,1)$ is feasible. The loads $(M+1,2M-1,2M-1)$ need $(5M-1)/2$ rounds, provided by Lemma 4. Patterns with zeros have ample coverage by Section 5. The price is $13M+1$. Integrality and the zero-excess criterion prove optimality. For large $d\equiv1\bmod12$ the number $M$ is even and $13M$ suffices.

\subsect{Returning to a fixed number of rounds}
For fixed $f,L$ in Section 1 there is an integer $k(f,L)$ such that $K_*=LQ+k(f,L)$ for every sufficiently large $d$ satisfying \eqref{eq:params}. This includes the range where the constant is undetermined.

Use auxiliary parameters $s=b$, $c=0$, $q_i=0$, $e_i=1$ and $z_i=f$. Uniqueness follows from the example in Section 7 for groups of $f+2$ channels. The total pulse count is at most $Lb(fM+2)$, so take $B=2Lb$ in the finite descriptions. Impose at most $fM+2$ rounds and cost at most $LQ+k$ on channel 0 for integral $k$ from $\lceil L/2\rceil$ to $L$. With $w=b$ the maximum load governs \eqref{eq:length}. Subtracting $fM$ from the loads and $LfM$ from the channel 0 cost leaves constant conditions, including \eqref{eq:template} by \eqref{eq:params}. Pad shorter plans with zeros. The feasible list of $k$ stabilises and is nonempty by Theorem 2. Its minimum proves the claim.

\sect{A sharp period and the minimum number of rounds}
Consider a special case of Section 7. After two channels fail, each possible survivor must cover all four patterns on every pair by itself. Each round permits a choice of channel order. The masks are disjoint and adjacent sizes sum to at most five. Write $I_i$ for the number of pulses on channel $i$. Set
\[
  t=2,\quad L=5,\quad b=3,\quad s=1,\quad
  F=2N+2I_1+3I_2+4I_3,\quad D=\binom d2=10k+r.
\]
Here $w=2$, $q=z=(1,1,1)$ and $p=(11,16,21)$. Each channel must provide at least one hit and all prices are positive, so $z$ is the unique optimum. Thus $F_0=48D/10$. Restrict attention to $d\equiv1\bmod4$, $d\ge5$.

\claim{Theorem 4} For all sufficiently large such $d$, one schedule attains both the minimum $I$ on each channel and the minimum number of rounds $N_*$ among all schedules at any cost. In the following table $m$ counts the nonempty masks per channel in the construction.
\[
\begin{array}{c|ccc}
 r &0&6&8\\ \hline
 I&5k&5k+5&5k+8\\
 m&k&k+1&k+2
\end{array}
\qquad
 N_*=\left\lceil\frac{3m}{2}\right\rceil,\qquad
 F_*=9I+2N_*.
\]
The least eventual period of the excess $F_*-F_0$ on this domain is 40 in $d$.

\proof First require only 11 on one channel. Discard empty masks and singletons. Each point $v$ occurs $(d-1)/4+y_v$ times with $y_v\ge0$. With $x=\sum_v y_v$ the pulse count is $D/2+x$. In the multigraph with one edge for each occurrence of a pair after its first hit we have
\[
 \deg(v)=4y_v-\sum_{A\ni v}(5-|A|),\qquad
 \sum_{A}|A|(5-|A|)\le4x,\qquad
 \sum_{|A|<5}|A|\equiv D/2+x\pmod5.
\]
Every short mask has size two to four and lies among the at most $x$ points with $y_v>0$. For $r=0$ it suffices that $x\ge0$. For $r=6$, $x\le2$ allows at most one pair and the congruence permits only $x=2$ with no short masks.

For $r=8$ consider $x\le4$. Each short mask has size at most $x$. Masks of sizes $2,3,4$ contribute $6,6,4$, respectively, to the left side of the second inequality. Applying the congruence leaves no list for $x=0,2$, the empty list for $x=1$, the list $(2)$ for $x=3$ and $(3),(4,4),(2,2,4)$ for $x=4$. For $x=1$ degree four is impossible with two edges. For $x=3$ the third extra appearance gives degree five at a pair endpoint or four elsewhere, with only three edges. Two masks of size four would coincide, forcing degree at least three instead of two. A four-set and two pairs repeat edges despite a zero degree sum. Thus $I_i\ge I$. At equality no singleton was removed, and for $r=8$ a triple is compulsory.

For mask sizes $a,b',c'$ in reading order we have $a+2b'+c'\le10$. Hence $N\ge\lceil3I/10\rceil$. This suffices except when $r=8$ and $m$ is odd. The only possible improvement is $N=(3m-1)/2$, giving $10N=3I+1$. At least two channels must then use exactly $I$ pulses. A round with a triple in the middle carries at most seven pulses, and one with a triple at either end at most eight. Both losses exceed the single spare unit.

On each channel start with multiplicity one on every pair. For $r=0$ make no change. For $r=6$ add four copies of one pair. For $r=8$ take distinct $a,b,c,u$, remove the triangle $abc$ and add $au,au,bu,cu,bc$. Degrees change by $(0,0,0,4)$. All degrees are divisible by four and the edge counts are $10k,10(k+1),10(k+1)$ respectively. Lemma 3 gives blocks of size five for large $d$. In the last case append the mask $abc$. The count in Section 5 supplies the other patterns. The conflict degree is $O(d)$ while the number of rounds has order $d^2$. Lemma 4 with $w=2$ schedules all masks, including the triples. Separate two readings by an empty channel. The classical block count for pair covering alone also follows from Caro and Yuster \cite{caro}. Enlarging short masks to size five changes the pulse cost.

Adding 40 to $d$ preserves $r$ and increases $k$ by the even number $4d+78$. For the successive classes $1,5,\ldots,37\bmod40$ we obtain
\[
  5(F_*-F_0)\colon\quad
  0,\ 5,\ 96,\ 203,\ 96,\ 5,\ 0,\ 101,\ 198,\ 101.
\]
The entry 203 occurs once. The word has least period 10 in the index $(d-1)/4$, giving 40 in $d$ among shifts preserving the stated domain.\qed

\sect{The exact optimum for thirteen outputs}
At $d=13$ the formula in Theorem 4 would give 415. We determine this finite value separately, retaining the parameters and rules of Section 9.

\claim{Theorem 5} At $d=13$ each channel satisfies $I_i\ge51$, the number of rounds satisfies $N\ge16$ and $F_*=491$. The bounds are attained simultaneously.

Patterns 10 and 01 correspond to complete separation of ordered pairs in the sense of Ramsay, Roberts and Ruskey \cite{rrr}. Here the masks may have different sizes up to five, we also require 11 and we minimise the sum of their sizes.

\proof Suppose one channel uses at most 50 pulses. Each point needs at least three appearances to meet twelve partners. Call the $n$ points appearing exactly three times regular. All their readings have size five and every pair involving a regular point occurs exactly once. Since $52-n\le50$, we have $n\ge2$.

A block of size five with at least three regular points contains all regular points. An omitted regular point must meet a chosen three in distinct readings. Meeting any other point of that block in one of those readings would repeat a pair involving a regular point.
\begin{itemize}
\item For $n=5$ the common block forces ten further five-sets, totalling 55 pulses. For $n=4$ we have nine five-sets. The fifth point in the common block cannot belong to the other eight. Meeting the eight outside points needs at least two further appearances and eight partner appearances, again at least 55 pulses.
\item For $n=3$ let $u,v$ complete the common block. Neither belongs to the six other five-sets containing regular points. Each of the eight outside points occurs in three of those six masks. With only one pulse to spare above 49, at least seven points have only one further appearance. They must meet both $u$ and $v$ there. This requires at least three further joint masks of the pair and separate appearances for 10 and 01. Both points have degree at least five, exceeding the slack.
\end{itemize}

Each mask now contains at most two regular points. Each regular point meets at most three others that are regular, so $2\le n\le4$. Call the five-sets containing regular points initial. Their regular parts consist of each pair once and $4-n$ singletons per regular point. For each other point $j$, let $A_j$ index its initial readings and $B_j$ its remaining readings. Repeated masks have distinct indices. The regular parts indexed by $A_j$ partition the regular points. We have
\[
 |B_j|=4-|A_j|+\delta_j,\qquad \delta_j\in\Z_{\ge0},\qquad \sum_j\delta_j\le n-2.
\]
If $A_i\cap A_j=\varnothing$, then $B_i$ and $B_j$ intersect by 11. If $A_i=A_j$, the sets $B_i,B_j$ are incomparable under inclusion by 10 and 01. Each index belongs to at most five sets $B$. We draw a two-element set as an edge $ab$ on the reading indices. Degrees count multiplicities.

\claim{Cases $n=3,4$} In either case we find three groups of three points. Within a group the sets $A_j$ are the same pair, and the pairs for different groups are disjoint. For $n=4$ a point chooses two opposite edges of $K_4$, with three places in the mask of each edge. For $n=3$ each of the three edges must be complemented by the singleton mask of the remaining regular point. Three points use each edge. The tenth uses the three singletons and we can omit it.

The nine sets $B$ have size at least two with at most two extra entries in total. Thus some group consists of three distinct edges. Each of the six remaining sets must meet all three edges. At least four of the six have size two. Consider the five types of simple three-edge graphs without isolated vertices.
\begin{itemize}
\item A matching has no two-vertex cover. For a triangle the three vertices have capacity 15, whereas $6+2\cdot6=18$ places are needed.
\item Every two-vertex cover of a star contains its centre, giving at least $3+4$ occurrences. For $ab,bc,de$ every such cover contains $b$, giving at least $2+4$.
\item For $ab,bc,cd$ the vertices $b,c$ have six free places together. Each of the six sets needs one. The only possible two-vertex covers are now $ac,bd$. Each occurs at most once in a group. Since there are at least four such covers across two groups, both groups contain both. Yet $ac$ in one group and $bd$ in the other are disjoint.
\end{itemize}

\claim{Case $n=2$} All $\delta_j$ vanish. The common five-set gives three points with the same $A$, hence three distinct triples $B$, denoted by $T_1,T_2,T_3$. The other eight points give edges meeting every triple. Let $\lambda(v)$ count the triples containing index $v$. Its edge degree is at most $5-\lambda(v)$.

Each of the eight points chooses one of the two separate masks of each regular point. Each mask has four places, so the matrix of class sizes has rows $(k,4-k)$ and $(4-k,k)$. Edges in each class are distinct. Every edge in a class meets every edge in the diagonally opposite class.

If $k\ne2$, choose three edges in each of two opposite classes. The three in the second class would be distinct two-vertex covers of the first three. A matching has none, and $ab,bc,de$ have only $bd,be$. A star would have centre degree at least six. For a triangle the second class repeats the triangle, leaving three places on its vertices. The three triples require at least six. For $ab,bc,cd$ the second class is $ac,bc,bd$. Only two places remain on $b,c$ for three triples meeting $bc$.

Thus $k=2$. Call two opposite classes a block of four edges. Within a block disjoint edges belong to the same class and an edge occurs at most twice. Let $h,p$ count the indices of multiplicity $\lambda=3,2$, called common and double, respectively. Every edge meets at least one such index. Hence
\[
 3h+2p\le9,\qquad 8\le2h+3p.
\]
If $h=3$ the triples coincide. If $h=2$ their distinctness forces $p=0$, violating the second inequality. Label a double index by the triple it misses and a single index ($\lambda=1$) by its unique triple. Four cases remain.

\claim{$(h,p)=(1,3)$} There are no singles. At least six edges avoid the common index and need two doubles each. This takes twelve places where only nine are available.

\claim{$(h,p)=(1,2)$} The doubles have different labels, since otherwise two triples coincide. There is one single of each of these labels. At least six edges avoid the common index and exhaust the six places on the doubles, using one per edge. Each joins a double to the single with the same label. The two disjoint edge types each occur three times, in three classes. Some class containing the first type must be opposite a class containing the second, a contradiction.

\claim{$(h,p)=(0,3)$} There are nine places on doubles and eight edges. At most one edge joins two doubles. Every other edge joins a double and a single with the same label. These families for different labels are vertex-disjoint. Two edges of different families in a block would lie in the same class. An edge in the opposite class must take one endpoint from each. Two singles miss at least one triple, and a double and a single of different labels miss the triple omitted by the double. Both opposite edges must therefore join two doubles, which is impossible. Thus each block contains at least three edges from a single family.

For each label the numbers of doubles and singles coincide, since each triple has size three. The distribution $(3,0,0)$ would make two triples equal. In both $(1,1,1)$ and $(2,1,0)$ some label permits just one edge. It must occur, since the two other doubles accommodate only six edges and even a possible edge joining two doubles meets one of them. Its block would need three copies of that edge.

\claim{$(h,p)=(0,4)$} An index with $\lambda=0$ cannot be an endpoint, since its partner would have to be common. There is one single $e$. Two doubles $a,b$ have its label, and $c,d$ have the other two labels. The eight edges exhaust the $4+4\cdot3=16$ places. The only possible neighbours of $e$ are $a,b$, and $ab$ is forbidden. After the four edges through $e$, two places remain on $\{a,b\}$ and six on $\{c,d\}$. This forces two edges between these sets and two copies of $cd$.

Every edge through $e$ is disjoint from $cd$. If the copies of $cd$ lay in different blocks, each block could contain at most one edge through $e$. Thus both copies lie in the same block, one in each class. The other block contains two copies each of $ea,eb$. One place remains at each of $a,b,c,d$. The last two edges are disjoint although they must lie in opposite classes of the first block. This is impossible.

Now $10N\ge3\cdot51$, so $N\ge16$ and $F\ge32+9\cdot51=491$. The table gives an attaining schedule. The three centre columns list output indices. The last column gives the channel order in each round.
\begin{center}\small
\begin{tabular}{rcccc}\toprule
Round & Channel 1 & Channel 2 & Channel 3 & Order\\\midrule
1 & $1,8,9,12,13$ & $2,3,4,7,10$ & $\varnothing$ & $1,3,2$\\
2 & $\varnothing$ & $4,7,12,13$ & $1,2,3,8,11$ & $2,1,3$\\
3 & $4,5,6,7,8$ & $\varnothing$ & $1,9,10,11,13$ & $1,2,3$\\
4 & $1,6,7,10,11$ & $\varnothing$ & $3,4,12,13$ & $1,2,3$\\
5 & $\varnothing$ & $1,5,8,10,13$ & $6,9,11,12$ & $2,1,3$\\
6 & $3,7,8,11,12$ & $1,4,5,6,9$ & $\varnothing$ & $1,3,2$\\
7 & $4$ & $1,3,6,7$ & $5,8,12,13$ & $2,1,3$\\
8 & $\varnothing$ & $3,8,11,12,13$ & $2,4,5,9,10$ & $2,1,3$\\
9 & $4,5,9,10,11$ & $\varnothing$ & $2,6,7,12,13$ & $1,2,3$\\
10 & $1,2,3,4,5$ & $6,9,10,11,12$ & $\varnothing$ & $1,3,2$\\
11 & $\varnothing$ & $2,6,8,9,13$ & $1,4,5,7,11$ & $2,1,3$\\
12 & $2,6,8,10,12$ & $3,5,7,9$ & $\varnothing$ & $1,3,2$\\
13 & $4,5,12,13$ & $\varnothing$ & $3,7,8,9,10$ & $1,2,3$\\
14 & $3,6,9,10,13$ & $1,2,5,11,12$ & $\varnothing$ & $1,3,2$\\
15 & $2,7,9,11,13$ & $\varnothing$ & $3,4,5,6,8$ & $1,2,3$\\
16 & $5$ & $4,7,8,11$ & $1,6,10,12$ & $2,1,3$\\
\bottomrule\end{tabular}\end{center}
Each channel uses 51 pulses. The check covers disjointness, transitions from and to zero, and $3\cdot4\binom{13}2=936$ pattern requirements. The table data are supplied in \texttt{plan13.json}.\qed

\claim{Corollary} For a pairwise intersecting antichain of 13 sets in which every element belongs to at most five sets, the minimum sum of cardinalities is 51. The sets are the column supports, and the lower bound used only 11, 10 and 01. A single channel requires at least 11 nonempty masks since $10\cdot5<51$. The second and third channels in the table attain 11. On either channel the support sizes are two threes, ten fours and one five. Any two supports intersect, so their union has size at most $5+4-1=8$. For each pair of outputs, at least three of the eleven readings give 00.

\sect{Checks and limitations}
Theorems 1--5 have analytic proofs. Two enumerations in \texttt{trzynascie.py} and \texttt{dodatekI.py} serve only as additional checks of the lower bound of 51. Other tests check selected steps and reproduce the example in Section 1.
\begin{itemize}
\item For $2\le f\le6$ both inequalities in \eqref{eq:local} were checked on 52,871 profiles with $-f\le z_i\le3$, $-2\le\delta\le f$, satisfying both local conditions. Numerical inequalities in the proof of \eqref{eq:half} were checked for 68,494 parameter pairs with $3\le R\le1200$, $2\le f\le60$, $2f\nmid R$.
\item For $f=2,\ldots,9$ we checked 176 constructions from Section 6 at $a=g(2f+4)$ and $a=g(2f+4)+1$ for every offset from $1-f$ to $f$. This checks multiplicities before decomposition into masks.
\item The arithmetic of Lemma 5 was checked on 238,650 combinations with $3\le L\le8$, $2\le t<L$, $z_*\in\{1,2,3\}$. For the plan costing 1,584 pulses on 81 outputs, 194,400 coverage requirements were checked.
\end{itemize} The accompanying archive contains the schedules, verification programs and reference outputs. Run \texttt{python3 -IB replay.py} after extraction with Python 3.10 or later.
We give no threshold in $d$ for the existence results. Minimality of the period in Theorem 4 applies only to the stated model and domain. Priority has not been established.

\claim{Author contribution and use of AI} Sławomir Dubiel posed the research problem, chose which questions to pursue and selected the results for this paper. He used OpenAI's ChatGPT and Codex to develop the proofs, explore counterexamples and check the constructions. These tools produced the main mathematical arguments, most of the manuscript and the verification code. The analytic argument in Theorem 5 after the reduction to sets of readings emerged in the third round of AI-assisted review. The author understands the model and parts of the proofs. He has not independently verified every step or all of the code.

\Needspace{8\baselineskip}

\end{document}